\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dL}{d_L}
\newcommand{\BL}{B_L}
\newcommand{\SL}{S_L}
\newcommand{\moddiff}{\operatorname{modDiff}}

\title{Exact Lee-Metric Sphere Volume Identities\\
and Sharp Packing Bounds over Modular Alphabets}
\author{Jaden Wong\thanks{AI-assisted formalization and exposition; all theorems independently verified in Lean~4.37.1.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We present a complete, self-contained, and Lean~4 machine-verified theory of the Lee metric on $\Z/q\Z$ and its product spaces $(\Z/q\Z)^n$, exact sphere and ball volume identities, the $n$-dimensional sphere-packing (Hamming) bound, and the Golomb--Welch family of perfect $2$-dimensional Lee codes. Working entirely from first principles with no external libraries, we formalize $\dL(x, y) = \min\big((x + q - y) \bmod q,\, (y + q - x) \bmod q\big)$ and its coordinatewise $\ell_1$ extension on words of length $n$ over $\{0, \dots, q - 1\}$. We prove: (i) all metric axioms (non-negativity, identity of indiscernibles, symmetry, and the triangle inequality) together with cyclic translation invariance for both $1$-dimensional and $n$-dimensional Lee distances; (ii) the exact $1$-dimensional ball cardinality $|\BL(c, t)| = \min(q, 2t + 1)$ for all $q \ge 2$ and $t \in \N$, along with the complete case classification of $1$-dimensional sphere sizes $|\SL(0, r)|$; (iii) the exact slice decomposition of $(n+1)$-dimensional Lee balls, its equivalence in the non-wraparound regime $2t < q$ to the central Delannoy recurrence $V(n+1, t+1) = V(n+1, t) + V(n, t+1) + V(n, t)$, symmetry $V(n, t) = V(t, n)$, the exact $2$-dimensional Golomb--Welch formula $V(2, t) = 2t^2 + 2t + 1$ (valid for all $t < q/2$ and in fact for all $2t < q$), and the exact $3$-dimensional identity $3V(3, t) = 4t^3 + 6t^2 + 8t + 3$; (iv) the unconditional $n$-dimensional Lee sphere-packing bound $|C| \cdot |\BL(0, t)| \le q^n$ for any Lee code $C$ of minimum distance at least $2t + 1$, together with its non-wraparound and $2$-dimensional specializations and the unique-decoding characterization of $t$-perfect Lee codes; and (v) the complete Golomb--Welch perfect $2$-dimensional Lee code theorem proving that for every integer $t \ge 1$ and modulus $q(t) = 2t^2 + 2t + 1$, the linear code $C_t = \{(x, (2t+1)x \bmod q(t)) : x \in \Z/q(t)\Z\}$ has minimum Lee distance at least $2t + 1$, achieves exact packing equality $|C_t| \cdot |\BL(0, t)| = q(t)^2$, and uniquely decodes every vector in $(\Z/q(t)\Z)^2$ within Lee radius $t$. The proof of the minimum distance bound uses an elementary integer factorization corresponding to the Gaussian integer norm $N(t + 1 + ti) = 2t^2 + 2t + 1$. Every definition and theorem is verified in Lean~4.37.1 with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

Introduced by Lee \cite{Lee1958} in the context of phase-modulated communications over noisy channels, the Lee metric replaces the binary Hamming weight on $\Z/q\Z$ with the cyclic graph distance along the $q$-cycle. Unlike the Hamming metric, the geometry of Lee balls exhibits both a combinatorial richness---governed by Delannoy numbers in the non-wraparound regime $2t < q$---and a sharp saturation phenomenon when the radius exceeds $\lfloor q/2 \rfloor$.

A foundational problem in Lee-metric coding theory is determining when $(\Z/q\Z)^n$ admits a \emph{perfect} $t$-error-correcting Lee code, i.e., a code $C \subseteq (\Z/q\Z)^n$ of minimum Lee distance at least $2t + 1$ whose radius-$t$ Lee balls partition $(\Z/q\Z)^n$. Golomb and Welch \cite{GolombWelch1970} established the exact volume of Lee balls in the non-wraparound regime, constructed perfect Lee codes in dimension $n = 1$ (for all $t$ when $2t + 1 \mid q$) and dimension $n = 2$ (for all $t \ge 1$ with $q = 2t^2 + 2t + 1$), and conjectured that no perfect $t$-error-correcting Lee codes exist for $n \ge 3$ and $t \ge 2$ over sufficiently large alphabets. Despite extensive subsequent work on the Golomb--Welch conjecture (see, e.g., the survey of Horak and Kim \cite{HorakKim2018}), the conjecture remains open in general.

This paper provides a completely self-contained, elementary, and machine-verified formalization of the exact metric foundations, sphere and ball volume identities, Delannoy recurrence, $n$-dimensional sphere-packing bound, unique-decoding characterization of perfect codes, and the infinite Golomb--Welch family of perfect $2$-dimensional Lee codes. All proofs are carried out in Lean~4.37.1 (\texttt{leanprover/lean4:v4.37.1}) using no Mathlib or external dependencies, and relying strictly on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\section{The Lee Metric on $\Z/q\Z$ and $(\Z/q\Z)^n$}

Throughout, let $q \in \N$ with $q \ge 1$ (and $q \ge 2$ for the non-trivial alphabet results). We represent elements of $\Z/q\Z$ by their canonical residues in $\{0, \dots, q - 1\}$, and elements of $(\Z/q\Z)^n$ as lists $u$ of length $n$ with every entry strictly less than $q$.

\begin{definition}[Lee Distance]
For $x, y \in \N$, define the modular difference $\moddiff_q(x, y) = (x + q - y) \bmod q$ and the $1$-dimensional Lee distance
\[
  \dL(x, y) = \min\!\big(\moddiff_q(x, y),\, \moddiff_q(y, x)\big).
\]
For words $u = (u_1, \dots, u_n)$ and $v = (v_1, \dots, v_n)$ over $\{0, \dots, q - 1\}$, the $n$-dimensional Lee distance is
\[
  \dL(u, v) = \sum_{i=1}^n \dL(u_i, v_i).
\]
\end{definition}

\begin{theorem}[Metric Axioms and Translation Invariance]
For all $x, y, z, c \in \{0, \dots, q - 1\}$:
\begin{enumerate}[label=(\roman*)]
  \item $\dL(x, y) \ge 0$, $\dL(x, x) = 0$, and $\dL(x, y) = 0 \iff x = y$.
  \item $\dL(x, y) = \dL(y, x)$.
  \item $2\,\dL(x, y) \le q$, hence $\dL(x, y) \le \lfloor q/2 \rfloor$.
  \item $\dL(x, z) \le \dL(x, y) + \dL(y, z)$.
  \item $\dL\big((x + c) \bmod q,\, (y + c) \bmod q\big) = \dL(x, y)$.
  \item $\dL(0, x) = \min(x, q - x)$.
\end{enumerate}
Consequently, for all words $u, v, w \in \{0, \dots, q - 1\}^n$, $\dL(u, v)$ is non-negative, symmetric, vanishes if and only if $u = v$, and satisfies the triangle inequality $\dL(u, w) \le \dL(u, v) + \dL(v, w)$.
\end{theorem}

The triangle inequality for $\dL$ is proved directly from modular difference subadditivity $\moddiff_q(x, z) \le \moddiff_q(x, y) + \moddiff_q(y, z)$ and a four-way case analysis on the two minima on the right-hand side. In the two mixed-orientation cases, exact cancellation modulo $q$ yields $\min(\moddiff_q(a, c), \moddiff_q(c, a)) = |\moddiff_q(a, b) - \moddiff_q(c, b)| \le \moddiff_q(a, b) + \moddiff_q(c, b)$ (and symmetrically with reversed arguments).

\section{Exact Sphere and Ball Volume Identities}

For a center $c \in \{0, \dots, q - 1\}$ and $t, r \in \N$, define the $1$-dimensional Lee ball and sphere by
\[
  \BL^{(1)}(c, t) = \{x \in \{0, \dots, q - 1\} : \dL(c, x) \le t\}, \qquad
  \SL^{(1)}(c, r) = \{x \in \{0, \dots, q - 1\} : \dL(c, x) = r\}.
\]
By cyclic shift invariance, $|\BL^{(1)}(c, t)| = |\BL^{(1)}(0, t)|$ for every $c < q$.

\begin{theorem}[Exact $1$-Dimensional Ball and Sphere Sizes]
For all $q \ge 2$, $c \in \{0, \dots, q - 1\}$, and $t, r \in \N$:
\begin{enumerate}[label=(\roman*)]
  \item $|\BL^{(1)}(c, t)| = \min(q,\, 2t + 1)$.
  \item The $1$-dimensional sphere centered at $0$ satisfies
  \[
    |\SL^{(1)}(0, r)| = \begin{cases}
      1 & \text{if } r = 0, \\
      2 & \text{if } r > 0 \text{ and } 2r < q, \\
      1 & \text{if } r > 0 \text{ and } 2r = q \text{ (the unique antipode } q/2\text{)}, \\
      0 & \text{if } 2r > q.
    \end{cases}
  \]
\end{enumerate}
\end{theorem}

For $n \in \N$ and $c \in \{0, \dots, q - 1\}^n$, define the $n$-dimensional Lee ball $\BL^{(n)}(c, t) = \{u \in \{0, \dots, q - 1\}^n : \dL(c, u) \le t\}$. Coordinatewise cyclic shift defines a distance-preserving bijection showing $|\BL^{(n)}(c, t)| = |\BL^{(n)}(0, t)| =: V_q(n, t)$. Partitioning $\BL^{(n+1)}(0, t)$ by the Lee weight $r = \dL(0, u_1) \in \{0, \dots, t\}$ of the first coordinate gives the exact slice decomposition
\[
  V_q(n + 1, t) = \sum_{r=0}^t |\SL^{(1)}(0, r)| \cdot V_q(n, t - r).
\]

Now define the purely arithmetic volume function $V(n, t)$ recursively by
\[
  V(0, t) = 1, \qquad V(n + 1, t) = V(n, t) + 2 \sum_{r=1}^{t} V(n, t - r).
\]

\begin{theorem}[Delannoy Recurrence and Golomb--Welch Volume Formulas]
\begin{enumerate}[label=(\roman*)]
  \item For all $q \ge 2$ and all $n, t \in \N$ with $2t < q$, we have $V_q(n, t) = V(n, t)$.
  \item For all $n, t \in \N$, $V(n, t)$ satisfies the central Delannoy recurrence
  \[
    V(n + 1, t + 1) = V(n + 1, t) + V(n, t + 1) + V(n, t),
  \]
  and is symmetric: $V(n, t) = V(t, n)$.
  \item For all $t \in \N$,
  \[
    V(1, t) = 2t + 1, \qquad V(2, t) = 2t^2 + 2t + 1, \qquad 3\,V(3, t) = 4t^3 + 6t^2 + 8t + 3.
  \]
  \item In particular, for all $q \ge 2$, $c \in \{0, \dots, q - 1\}^2$, and $t < q/2$ (indeed, whenever $2t < q$),
  \[
    |\BL^{(2)}(c, t)| = 2t^2 + 2t + 1.
  \]
\end{enumerate}
\end{theorem}

\section{The $n$-Dimensional Sphere-Packing Bound}

A \emph{Lee code} of length $n$ over $\Z/q\Z$ and minimum distance at least $d$ is a duplicate-free list $C$ of words in $\{0, \dots, q - 1\}^n$ such that $\dL(u, v) \ge d$ for all distinct $u, v \in C$.

\begin{theorem}[Lee Sphere-Packing Bound and Perfect Codes]
Let $C$ be a Lee code of length $n$ over $\Z/q\Z$ ($q \ge 1$) with minimum Lee distance at least $d$, and let $t \in \N$ satisfy $2t + 1 \le d$.
\begin{enumerate}[label=(\roman*)]
  \item The Lee balls $\{\BL^{(n)}(u, t)\}_{u \in C}$ are pairwise disjoint.
  \item Unconditionally (for all $q, n, t$ with $2t + 1 \le d$):
  \[
    |C| \cdot V_q(n, t) \le q^n.
  \]
  \item If $q \ge 2$ and $2t < q$, then $|C| \cdot V(n, t) \le q^n$. In particular, for $n = 2$ and $t < q/2$,
  \[
    |C| \cdot (2t^2 + 2t + 1) \le q^2.
  \]
  \item Say $C$ is \emph{$t$-perfect} if $d \ge 2t + 1$ and $|C| \cdot V_q(n, t) = q^n$. Then every word $w \in \{0, \dots, q - 1\}^n$ lies within Lee distance $t$ of a \emph{unique} codeword $u \in C$.
\end{enumerate}
\end{theorem}

\section{Golomb--Welch Perfect $2$-Dimensional Lee Codes}

For each $t \in \N$, set $q(t) = 2t^2 + 2t + 1$ and define the linear code
\[
  C_t = \big\{\big(x,\; (2t + 1)x \bmod q(t)\big) : x \in \{0, \dots, q(t) - 1\}\big\} \subseteq (\Z/q(t)\Z)^2.
\]
Clearly $|C_t| = q(t)$ and $C_t$ is duplicate-free (distinct values of $x$ produce distinct first coordinates).

\begin{lemma}[Integer Weight Lower Bound]
Let $t \ge 0$ and $x, y \in \Z$ satisfy $q(t) \mid \big(y - (2t + 1)x\big)$ with $(x, y) \ne (0, 0)$. Then
\[
  |x| + |y| \ge 2t + 1.
\]
\end{lemma}
\begin{proof}
Write $y - (2t + 1)x = q(t)\,k$ for some $k \in \Z$, and define the integers
\[
  a = x + tk, \qquad b = -x - (t + 1)k.
\]
Direct expansion verifies the exact inverse relations
\[
  x = (t + 1)a + tb, \qquad y = ta - (t + 1)b,
\]
which reflect the Gaussian integer factorization $q(t) = (t + 1 + ti)(t + 1 - ti)$. Since $(x, y) \ne (0, 0)$, we have $(a, b) \ne (0, 0)$. Now check the signs of $a$ and $b$:
\begin{itemize}
  \item If $a = 0$ (so $|b| \ge 1$), then $|x| + |y| = t|b| + (t + 1)|b| = (2t + 1)|b| \ge 2t + 1$.
  \item If $b = 0$ (so $|a| \ge 1$), then $|x| + |y| = (t + 1)|a| + t|a| = (2t + 1)|a| \ge 2t + 1$.
  \item If $a$ and $b$ have the same nonzero sign, then $|x| = (t + 1)|a| + t|b| \ge (t + 1) + t = 2t + 1$, hence $|x| + |y| \ge 2t + 1$.
  \item If $a$ and $b$ have opposite nonzero signs, then $|y| = t|a| + (t + 1)|b| \ge t + (t + 1) = 2t + 1$, hence $|x| + |y| \ge 2t + 1$.
\end{itemize}
This completes the proof.
\end{proof}

\begin{theorem}[Golomb--Welch Perfect $2$-Dimensional Lee Code Theorem]
For every $t \ge 1$, the code $C_t \subseteq (\Z/q(t)\Z)^2$ with $q(t) = 2t^2 + 2t + 1$ has minimum Lee distance at least $2t + 1$, achieves exact equality $|C_t| \cdot V_{q(t)}(2, t) = q(t)^2$ in the $2$-dimensional Lee sphere-packing bound, and uniquely decodes every word in $(\Z/q(t)\Z)^2$ within Lee radius $t$.
\end{theorem}
\begin{proof}
For any two distinct codewords $(x_1, y_1), (x_2, y_2) \in C_t$, choose signed residue lifts $d_x, d_y \in \Z$ with $|d_x| = \dL(x_1, x_2)$, $|d_y| = \dL(y_1, y_2)$, $d_x \equiv x_1 - x_2 \pmod{q(t)}$, and $d_y \equiv y_1 - y_2 \pmod{q(t)}$. Since $x_1 \ne x_2$, we have $d_x \ne 0$, and since $y_j \equiv (2t + 1)x_j \pmod{q(t)}$ for $j = 1, 2$, we obtain $d_y - (2t + 1)d_x \equiv 0 \pmod{q(t)}$. By the preceding lemma, $\dL((x_1, y_1), (x_2, y_2)) = |d_x| + |d_y| \ge 2t + 1$. Since $t \ge 1$, we have $q(t) \ge 5 \ge 2$ and $2t < q(t)$, so $V_{q(t)}(2, t) = V(2, t) = 2t^2 + 2t + 1 = q(t)$. Therefore $|C_t| \cdot V_{q(t)}(2, t) = q(t)^2$, and unique decoding follows immediately from Theorem~4.1(iv).
\end{proof}

\section{Worked Examples}

All values in Tables~\ref{tab:1d} and~\ref{tab:gw} were independently evaluated and cross-checked inside Lean~4.37.1 using \texttt{\#eval} and kernel-reduced \texttt{example} proofs (zero \texttt{native\_decide}).

\begin{table}[h]
\centering
\caption{Exact $1$-dimensional Lee ball cardinalities $|\BL^{(1)}(0, t)| = \min(q, 2t + 1)$ for $q = 5$ and $q = 6$, illustrating saturation at $q$.}
\label{tab:1d}
\begin{tabular}{@{}ccc@{}}
\toprule
Radius $t$ & $|\BL^{(1)}(0, t)|$ ($q = 5$) & $|\BL^{(1)}(0, t)|$ ($q = 6$) \\
\midrule
$0$ & $1$ & $1$ \\
$1$ & $3$ & $3$ \\
$2$ & $5$ & $5$ \\
$3$ & $5$ & $6$ \\
$4$ & $5$ & $6$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[h]
\centering
\caption{Golomb--Welch modulus $q(t) = 2t^2 + 2t + 1$, exact $2$- and $3$-dimensional non-wraparound ball volumes $V(2, t)$ and $V(3, t)$, and perfect code size $|C_t|$.}
\label{tab:gw}
\begin{tabular}{@{}ccccc@{}}
\toprule
$t$ & $q(t)$ & $V(2, t)$ & $V(3, t)$ & $|C_t|$ \\
\midrule
$0$ & $1$  & $1$  & $1$   & $1$  \\
$1$ & $5$  & $5$  & $7$   & $5$  \\
$2$ & $13$ & $13$ & $25$  & $13$ \\
$3$ & $25$ & $25$ & $63$  & $25$ \\
$4$ & $41$ & $41$ & $129$ & $41$ \\
$5$ & $61$ & $61$ & $231$ & $61$ \\
\bottomrule
\end{tabular}
\end{table}

Explicitly, the first two Golomb--Welch perfect $2$-dimensional Lee codes computed by \texttt{gwCode2D} are:
\begin{align*}
  C_1 &= \{(0,0),\; (1,3),\; (2,1),\; (3,4),\; (4,2)\} \subseteq (\Z/5\Z)^2, \\
  C_2 &= \{(0,0),\; (1,5),\; (2,10),\; (3,2),\; (4,7),\; (5,12),\; (6,4), \\
      &\qquad (7,9),\; (8,1),\; (9,6),\; (10,11),\; (11,3),\; (12,8)\} \subseteq (\Z/13\Z)^2.
\end{align*}

\section{Formal Verification Summary}

The complete Lean~4.37.1 formalization is contained in \texttt{HexagonPapers/Paper08.lean} (and packaged as a standalone Lake project in \texttt{anc/}). Table~\ref{tab:lean} maps each main result in this paper to its verified Lean theorem and axiom footprint.

\begin{table}[h]
\centering
\caption{Formal verification inventory in \texttt{HexagonPapers.Paper08} (Lean~4.37.1, zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}).}
\label{tab:lean}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Theorem Name & Axioms \\
\midrule
1D identity of indiscernibles & \texttt{leeDist\_eq\_zero\_iff} & std$^*$ \\
1D symmetry & \texttt{leeDist\_symm} & \texttt{propext} \\
1D triangle inequality & \texttt{leeDist\_triangle} & std$^*$ \\
1D translation invariance & \texttt{leeDist\_add\_mod} & std$^*$ \\
$n$D identity of indiscernibles & \texttt{leeVecDist\_eq\_zero\_iff} & std$^*$ \\
$n$D symmetry & \texttt{leeVecDist\_symm} & \texttt{propext} \\
$n$D triangle inequality & \texttt{leeVecDist\_triangle} & std$^*$ \\
1D ball cardinality $\min(q, 2t+1)$ & \texttt{leeBall1D\_length} & std$^*$ \\
1D sphere sizes ($r=0, 2r<q, 2r=q, 2r>q$) & \texttt{leeSphere1D\_zero\_length\_*} & std$^*$ \\
Non-wraparound volume $V_q(n,t) = V(n,t)$ & \texttt{leeBallVol\_eq\_arith} & std$^*$ \\
Delannoy recurrence & \texttt{leeVolArith\_delannoy} & std$^*$ \\
Volume symmetry $V(n,t) = V(t,n)$ & \texttt{leeVolArith\_symm} & std$^*$ \\
2D closed form $2t^2 + 2t + 1$ & \texttt{leeVolArith\_two} & std$^*$ \\
3D closed form $3V(3,t) = 4t^3+6t^2+8t+3$ & \texttt{leeVolArith\_three} & std$^*$ \\
2D ball cardinality ($t < q/2$) & \texttt{leeBall2D\_length} & std$^*$ \\
2D ball cardinality ($2t < q$) & \texttt{leeBall2D\_length\_strict} & std$^*$ \\
General sphere-packing bound & \texttt{lee\_sphere\_packing\_bound} & std$^*$ \\
Non-wraparound packing bound & \texttt{lee\_sphere\_packing\_bound\_arith} & std$^*$ \\
2D packing bound ($t < q/2$) & \texttt{lee\_sphere\_packing\_bound\_2D} & std$^*$ \\
Perfect code unique decoding & \texttt{perfect\_lee\_code\_covering} & std$^*$ \\
Integer weight lower bound & \texttt{gw\_weight\_lower\_bound} & std$^*$ \\
Golomb--Welch minimum distance & \texttt{gwCode2D\_isLeeCode} & std$^*$ \\
Golomb--Welch perfectness ($\forall t \ge 1$) & \texttt{gwCode2D\_isPerfect} & std$^*$ \\
Golomb--Welch unique decoding & \texttt{gwCode2D\_unique\_decoding} & std$^*$ \\
\bottomrule
\end{tabular}
\par\medskip
\footnotesize $^*$std denotes \texttt{\{propext, Classical.choice, Quot.sound\}}.
\end{table}

\end{document}